\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=30mm,headheight=15pt,headsep=17pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{183854}
\definecolor{accent}{HTML}{106362}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,pdfauthor={Saman Farhat},pdftitle={Packing transversal bases in different matroids}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\cl}{\operatorname{cl}}

\newcommand{\hd}[1]{\subsection*{#1}}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pf}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par\smallskip}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Packing transversal bases in different matroids}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Packing transversal bases in different matroids},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Packing transversal bases in different matroids}{Saman Farhat}

\begin{abstract}
Let $M_1,\ldots,M_k$ be matroids of rank $m$ on the union of $m$ disjoint sets $Y_1,\ldots,Y_m$, with every $Y_i$ spanning every matroid. If $m\ge\min\{k^2,T(k)\}$, where $T(k)$ has order $k^{3/2}$, there are $k$ pairwise disjoint transversals of the $Y_i$, the $j$th a basis of $M_j$. Read as columns of an array, these transversals may each have their own independence test, and their number may be of order $m^{2/3}$. The construction uses polynomially many independence queries and is local: when $m\ge T(k)$ and the other $k-1$ columns are filled, an extra entry can be placed in a partially filled column by changing at most eleven cells, counting the new cell. The exchanges follow a short directed cycle with at most one borrowed element from each column. When no such cycle exists, a triangle-free graph bounds the number of possible exchanges. Under the same bound on $m$, contraction completes prescribed independent entries in several columns to bases, with no label repeated and no prescribed entry moved, provided $m$ further disjoint rows span every matroid.
\end{abstract}
\par

\section{A different independence test in each column}
Consider an array in which each row supplies a set of labels. We want each column to take one label from each row, with no reuse. Which choices constitute a basis may depend on the column. In Rota's basis conjecture~\cite{HR} there is a single matroid, the rows are its bases, and every column must again be a basis. Different tests arise even for that matroid if an initial part of each column is fixed. Contracting the prescribed entries gives a different independence test for each column: a remaining set is independent there exactly when its union with the prescribed entries is independent. We ask how many columns can be filled at once when the tests differ.

Throughout, matroids are finite. A basis is a maximal independent set, all bases of a matroid have the same size, its rank, and a set spans if its rank equals the rank of the matroid. The closure of a set consists of the labels it spans. A transversal of disjoint sets $Y_1,\ldots,Y_m$ takes exactly one element from each, and a partial transversal takes at most one from each.

Formally, the rows are disjoint sets $Y_1,\ldots,Y_m$ of labels, and column $j$ is tested by a matroid $M_j$ of rank $m$ on their union. A cell is the place of a row in a column, and its entry is the label placed there. A column is full when it is a transversal and a basis of its own matroid. We assume that every row spans every matroid. Each column can then be filled by itself, greedily, one row at a time, since a set of fewer than $m$ entries cannot span a row of rank $m$. The difficulty is to fill $k$ columns while using no label twice. Let $k\ge1$, put $s=k-1$, the number of columns already full when the last one is being filled, and define
\[
  T(k)=1+\lfloor s(4+\sqrt{8s+33})\rfloor,\qquad
  L(k)=\min\{k^2,T(k)\}.
\]
\begin{theorem}\label{main}
Let $M_1,\ldots,M_k$ be rank-$m$ matroids on the union of $m$ disjoint sets $Y_i$. Suppose every $Y_i$ spans every $M_j$. If $m\ge L(k)$, there are pairwise disjoint transversals $B_j$ such that $B_j$ is a basis of $M_j$ for every $j$.
\end{theorem}

The two thresholds come from two proofs of the theorem, and the second is the smaller from $k=16$ on. Since $T(k)=(2\sqrt2+o(1))k^{3/2}$, as is checked at the end of the paper, the bound guarantees a number of columns of order $m^{2/3}$.

\paragraph{Context.}
Rota's basis conjecture asks for $m$ disjoint transversal bases when the rows are bases of one rank-$m$ matroid. Montgomery and Sauermann~\cite[Theorem 1.5]{MS} give $(1-o(1))m$ such bases in that setting. Geelen and Humphries~\cite[Theorem 1.1]{GH} let the matroid change with the column, but require all of them to be paving, which means that every minimal dependent set has $r$ or $r+1$ elements in a matroid of rank $r$. For $m\ge3$ they obtain all $m$ columns from $m$ disjoint rows of $m$ labels, assuming only that row $i$ is a basis of the rank-$m$ paving matroid of column $i$. Here the matroids can be arbitrary, but every row must span all of them.

\paragraph{A small obstruction.}
For arbitrary matroids the square case, with as many columns as rows, can fail. Take two rows $\{a_0,a_1\}$ and $\{b_0,b_1\}$. In the first rank-two matroid the parallel classes are $\{a_i,b_i\}$ for $i=0,1$. In the second they are $\{a_i,b_{1-i}\}$. Any two elements of one class are dependent, and a basis takes one element from each class. Each row is a basis in both. Choosing $a_i,b_j$ for the first column requires $i\ne j$, which makes the remaining pair parallel in the second. Thus the full square assertion with different matroids can fail even for partition matroids, in which a set is independent exactly when it takes at most one element from each class of a partition. Geelen and Humphries~\cite{GH} use these two matroids to show that their theorem fails for two rows.

The proof gives more than existence. Suppose the first $k-1$ columns have already been filled and the last is an independent partial transversal disjoint from them. Any specified missing row can be added to this last column while keeping its occupied rows, and each full column is a basis afterwards. All previously filled cells in these $k$ columns may be reassigned. If $m\ge T(k)$, at most eleven cells need change, counting the new cell. Each of the two constructions, for $m\ge k^2$ and for $m\ge T(k)$, takes polynomially many independence queries.

The case of fixed initial parts, which first produced different tests, is an application.
\begin{corollary}\label{partial}
Let $M_1,\ldots,M_k$ be matroids of rank $m+p$. Prescribe in each column $j$ a set $P_j$ of $p$ entries, one in each of $p$ rows common to all columns, such that $P_j$ is independent in $M_j$ and no label is repeated. Suppose that $m$ further rows are given. They are pairwise disjoint, they use no prescribed label, and each of them spans every $M_j$. If $m\ge L(k)$, each column can be completed to a basis by adding one entry from each further row, with no repeated label.
\end{corollary}
\begin{proof}
For column $j$ contract its prescribed set $P_j$ and restrict to the further rows. Write $M$ for $M_j$ and $r_M$ for its rank function. A set $X$ has rank $r_M(X\cup P_j)-r_M(P_j)$ in the contraction, so the contraction has rank $m$, and each further row $Y$ has rank $r_M(Y\cup P_j)-r_M(P_j)=m$ there, because $Y$ spans $M$ and $P_j$ is independent of size $p$. The further rows are disjoint, so Theorem~\ref{main} applies to them. Restore $P_j$.
\end{proof}
At $k=100$ the quadratic condition requires $10\,000$ further rows, while $T(100)=3\,240$. No constraint is imposed on the leftover labels, those left unused by the completed columns.

The rows must be disjoint: for $k=2$, four equal rows forming the only basis of a rank-four free matroid admit no two disjoint transversal bases. If they share a label, replace each occurrence by a parallel copy. The proof then gives one occurrence from each row and no occurrence used twice.

\paragraph{Idea of the proof.}
Columns are filled in order, and the entries of a column are inserted one at a time. Let $D$ be the column being filled and $a$ the row of the next entry. If some unused label of row $a$ is independent of $D$ in the matroid of $D$, insert it. Otherwise all of them lie in the closure of $D$, and each can replace an entry of $D$. The entries a label $w$ can replace form its \emph{support}, the smallest set of entries of $D$ that spans $w$. Remove such an entry $d$ and insert $w$, which leaves $D$ independent with its old span, and fill the row of $d$ with a new label $b$ of that row outside the closure of $D$. The row spans the matroid, so such a label exists. If $b$ is unused, the insertion is complete. Otherwise $b$ lies in a full column, and it is released by replacing several entries of that column at once, along a directed cycle (Section~\ref{cyc}).

Two counts decide when a cycle exists. With unused labels only, one exists whenever more than $k$ of the labels $b$ lie in the same full column, and this yields $m\ge k^2$. Otherwise labels in use elsewhere are also allowed if they can be released, each from a different column, and only cycles of length at most three are used. These moves change at most eleven cells (Sections~\ref{bor} and~\ref{sim}). If no such cycle exists, the possible replacements are few enough to count, and the count forces $m\le s(4+\sqrt{8s+33})$. Our use of supports to control several simultaneous replacements was motivated by a criterion of Mira~\cite{Mira} for a simultaneous exchange between two bases with required and forbidden labels. We give the exchange argument in full, beginning in Section~\ref{cand} with the insertion step and the definition of supports.

\section{An insertion and its candidate rows}\label{cand}
All exchanges are controlled by \emph{supports}. Write $\cl$ for closure in the matroid of the column being discussed and $r$ for its rank function. We refer to a row of a column, together with its entry, as a \emph{position}. Let $D$ be an independent set and let $w\in\cl(D)$. The \emph{support} of $w$ is the unique smallest subset of $D$ spanning $w$. Indeed two spanning subsets $A,A'$ of $D$ have spanning intersection by submodularity $r(X)+r(Y)\ge r(X\cup Y)+r(X\cap Y)$ of the rank function, applied to $A\cup\{w\}$ and $A'\cup\{w\}$. For $w\notin D$, the support consists of the $d$ with $D-d+w$ independent, since this holds exactly when $w\notin\cl(D-d)$. Here signs denote deletion and adjunction. We say that a label hits a position when its support contains the entry there. A loop has empty support. A family of labels spanned by $D$ has rank at most the size of the union of its supports, because that union spans the family.

Suppose now that $s$ columns are full, and that we want to fill a new column $D$, an independent partial transversal disjoint from them. Here $s$ is the actual number already filled, so we use the bounds for $k=s+1$; this is legitimate because $s+1\le k$ and $L$ is nondecreasing. For $s=0$ greedy insertion works, since each row spans the matroid of $D$. Assume $s>0$ and fix a missing row $a$ of $D$. Write $U_i$ for the labels of row $i$ that are unused anywhere, that is, absent from every column.

Work first in the matroid of $D$. If some $w\in U_a$ lies outside $\cl(D)$, insert it. Otherwise all of $U_a$ lies in $\cl(D)$. The row $Y_a$ spans this matroid and has rank $m$, and $U_a$ is obtained from it by removing at most $s$ labels, namely those used in the full columns. Deleting $t$ labels lowers the rank by at most $t$, so $U_a$ has rank at least $m-s$. Its supports in $D$ therefore cover at least $m-s$ positions. Choose one such row $i$ per covered position, with a witness $w_i\in U_a$ whose support contains the entry $d_i$ there.

\lab{Candidates}For each such $i$ choose a label $b_i\in Y_i$ outside $\cl(D)$, and call it the candidate at $i$. It exists because the row $Y_i$ spans the matroid of $D$. If $b_i$ is unused, replace $d_i$ by $b_i$ and insert $w_i$ in row $a$. Indeed $D-d_i+w_i$ is independent with the old span, so $b_i$ extends it.

Otherwise $b_i$ is in a full column; it cannot be in $D$, since $b_i\notin\cl(D)$. Group these candidate rows by that column, so that each row is assigned to exactly one column. Write $I_B$ for the group of rows assigned to $B$ and $q_B=|I_B|$. Thus
\[
                       z=\sum_B q_B\ge m-s.                    \tag{1}
\]
It suffices to release any one of the selected candidates $b_i$, that is, to take it out of its column by an exchange after which every column is still a basis, without losing the witness $w_i$.

\section{When several replacements work}\label{cyc}
A candidate $b_i$ in a full column is released by replacing several entries of that column at once. In a full column $B$ write $b_j^B$ for its label of row $j$. For each row $i$, some labels of $Y_i$ outside $B$ are designated as \emph{available alternatives}: labels that are allowed to enter $B$. Draw an arrow $i\to j$ when an available alternative from row $i$ has $b_j^B$ in its support, computed in the matroid of $B$. Keep a specified witnessing label on each arrow used.

\lab{Cycle lemma}Suppose a directed cycle has witnesses whose supports meet the old entries of its cycle just at the respective next vertices. Replacing the cycle entries by those witnesses preserves the basis.

\pf Keep all other entries. Let $x$ be the new label at a vertex. Its support together with $x$ is a circuit, so each member lies in the span of the others. The next old entry belongs to that support, and every other member lies outside the cycle and is retained. Hence with the new labels and the retained entries one can span the next old entry at every vertex. Thus the new column spans the old basis and has the correct size.\done

A shortest directed cycle has the required support property if all arrows of each chosen witness are drawn. Indeed, a witness that hit a second old entry of the cycle would provide an arrow to that entry, and that arrow followed by the part of the cycle leading back to its tail is a shorter directed cycle. We will also assign colors to witnesses and use only cycles whose arrows have distinct colors. For a shortest cycle with distinct colors, a second hit on the cycle would give a shorter cycle using a subset of the same colors, so the argument still applies. A loop counts as a cycle.

\hd{A quadratic bound using only unused labels}
Take the unused labels as the available alternatives, so that row $i$ offers $U_i$, and use only the vertices $I_B$. Each $U_i$ has rank at least $m-k$ in this matroid, because at most $k=s+1$ labels of row $i$ are in use, one in each full column and at most one in $D$. Since $B$ is a basis, all of $U_i$ lies in $\cl(B)$. If $q_B>k$, its supports must hit an entry of $B$ at a row in $I_B$: they cover at least $m-k$ entries, while $B-I_B$, the column with the entries at the rows $I_B$ removed, has only $m-q_B<m-k$ entries. Every vertex then has an outgoing arrow. Take a shortest cycle. Its replacement frees a candidate $b_i$ for every vertex $i$, and the insertion of Section~\ref{cand} goes through. None of the vertices is the missing row $a$, and the new labels come from the rows in $I_B$, so $w_i$ is still available.

Thus failure would imply $q_B\le k$ for every $B$, hence $z\le sk$. By (1) this is impossible when $m\ge k^2$, since then $z\ge m-s\ge k^2-s=sk+1$. We now allow a witness to come from a different full column.

\section{Finding labels we can borrow}\label{bor}
To do without a group of more than $k$ rows, we also allow as witnesses labels that are in use in other full columns, namely entries that can be released from their column. In each full column $C$ use the graph of Section~\ref{cyc} on all $m$ rows, with the unused labels $U_i$ as the alternatives of row $i$, and keep the loops. For a nonloop arrow $i\to j$ require in addition that its witnessing label hits $j$ and \emph{misses its own position} $i$. Call the entry of row $i$ \emph{available for borrowing} if either of the following holds.
\begin{itemize}
\item There is a loop at $i$.
\item At least six other vertices $j$ have both arrows $i\to j$ and $j\to i$ under this rule.
\end{itemize}
An entry that passes the test can be released. A loop releases the entry by using an unused label of its row. Each of the six possible partners in the second case gives a genuine two-cycle, because both witnessing labels miss their own positions. We can exclude any five partners and still make the exchange.

\lab{Counting lemma}At most $2k+4$ entries in $C$ fail this borrowing test.

\pf Let $l$ be their number and let $F$ be their set of rows. Each of these vertices has no loop. Consequently every position hit by $U_i$ gives an outgoing arrow from $i$ that meets the requirement, since a witnessing label cannot hit $i$ itself. As in Section~\ref{cyc}, $U_i$ has rank at least $m-k$ in the matroid of $C$, so it hits at least $m-k$ positions. At most $m-l$ positions lie outside $F$, so at least $l-k$ arrows go from $i$ to $F$, and at least $l(l-k)$ arrows join two vertices of $F$. Among the $l$ vertices there are at most $\binom l2$ unordered pairs, with at most $5l/2$ pairs contributing a second arrow: a pair does so only if it is a mutual pair in the second case, and each vertex of $F$ has at most five mutual partners there, or it would pass the test. Hence
\[
                   l(l-k)\le\binom l2+5l/2 ,
\]
which gives the bound, including $l=0$: for $l>0$ it says $l\le 2k+4$ after division by $l$.\done

Write $f_i$ for the number of full columns in which the entry of row $i$ fails this test. Summed over the entire array, the lemma gives
\[
                         \sum_i f_i\le s(2k+4).                 \tag{2}
\]
All tests use the same initial arrangement and its unused labels. The next step ensures the chosen moves can be performed together.

\section{Using up to three other columns}\label{sim}
Fix a full column $B$ and use the $q=q_B$ vertices of $I_B$. For row $i$ allow as witnesses in the matroid of $B$ all of $U_i$ and each of its entries that is available for borrowing in a full column $C\ne B$. Call such a $C$ a \emph{source column}, and give the witness borrowed from it the color $C$. Give every unused label a private color, different from all column colors. Draw \emph{all} arrows of each witness inside $I_B$, including loops, and call the result the \emph{full graph} of $B$. Only cycles whose arrows have distinct colors are used below, so each source column supplies at most one witness of a cycle.

\lab{Repair lemma}If there is a directed cycle of length at most three whose arrows have distinct colors, we can fill the new cell of $D$.

\pf Take a shortest such cycle and select its witnesses. Their supports meet the cycle only at the required next vertices by Section~\ref{cyc}, so the cycle lemma applies in $B$ once every witness is free to enter $B$. A private witness already is. Witnesses from other columns come from distinct columns. Release them there by the borrowings of Section~\ref{bor}, keeping the released labels for $B$.

Each borrowing uses an unused label of its own row and, in a two-cycle, one of the partner's row. To see that this works simultaneously, and that no label of row $a$ is used, exclude the missing row $a$ and all other cycle rows as partners. Also exclude the partners of earlier borrowings on this cycle. At most $1+2+2=5$ other rows are excluded for any borrowing, so one of the six partners remains. The cycle rows themselves are distinct. A cycle row using a private unused label needs no borrowing. Consequently all uses of unused labels are from distinct rows, and none uses row $a$. In particular every $w_i$ is still unused.

Perform the cycle exchange in $B$. It frees the chosen $b_i$ for every cycle row $i$. Use one such $i$ to put $b_i$ in $D$ in place of $d_i$ and fill the vacancy by $w_i$ as in Section~\ref{cand}; this is still possible, because $D$ has not changed. All affected full columns remain bases.\done

\hd{Size of the move}
A cycle has at most three rows, and each borrowing changes at most two cells of its source column. There are thus at most six changes in the source columns, three in $B$ and two in $D$, counting the new cell. For Corollary~\ref{partial} the prescribed entries have already been contracted, hence are untouched.

\section{Forcing a short cycle}
Suppose the repair of Section~\ref{sim} fails, so that the full graph of $B$ has no cycle of length at most three with distinct colors. For $i\in I_B$ the witnesses allowed for row $i$ in Section~\ref{sim} have rank at least $m-2-f_i$ in the matroid of $B$. Indeed, starting from $Y_i$, which has rank $m$ there, we discard at most its entry in $D$, its entry in $B$ and its entries in the $f_i$ full columns where row $i$ fails the borrowing test; deleting $t$ labels lowers the rank by at most $t$.

Take a maximal independent subset of these witnesses. It has at least $m-2-f_i$ members. Its labels can be matched to distinct positions of $B$ lying in their supports. This is Hall's theorem: for any subfamily, the union of its supports spans that subfamily, which is independent, so it has at least as many entries as the subfamily has labels. Keep the matched arrows with heads inside $I_B$. Only $m-q$ positions of $B$ lie outside $I_B$, so we retain at least $q-2-f_i$ arrows from $i$. They have distinct heads and distinct colors, since there is only one label per row from a given source column. Discarding arrows is just for counting: a short cycle with distinct colors found here would also be present in the full graph of Section~\ref{sim}, so there is none.

There are no loops, a loop being a cycle of length one. If two vertices have arrows in both directions, these arrows must have the same color, or we can repair. Form the undirected graph $G$ of these mutual pairs. At a vertex the colors on such edges are distinct, because each edge carries an arrow leaving that vertex, and such arrows have distinct colors. Any triangle therefore supplies a directed cycle on three distinct colors, since consecutive edges of a triangle meet at a vertex. Thus the graph is triangle-free.

It has at most $q^2/4$ edges. Indeed, in a triangle-free graph the degrees at the ends of an edge sum to at most $q$. Summing over edges gives $\sum_v d(v)^2\le qe$ for $e$ edges, where $d(v)$ is the degree of $v$, while Cauchy--Schwarz gives $\sum_v d(v)^2\ge(2e)^2/q$ for $q>0$. Hence $4e^2/q\le qe$ and $e\le q^2/4$. Each unordered pair of vertices carries at most one arrow unless it is a mutual pair. Counting at most one arrow per unordered pair, plus the mutual pairs, now gives
\[
                q(q-2)-\sum_{i\in I_B} f_i
                    \ \le\ \binom q2+\frac{q^2}{4}.
\]
In particular,
\[
                 \sum_{i\in I_B} f_i\ge q^2/4-3q/2 .           \tag{3}
\]

\section{Completing the extension theorem}
The groups $I_B$ are disjoint as sets of rows. This is the reason for assigning each candidate row to a single full column in Section~\ref{cand}: summing (3) over the groups counts no $f_i$ twice. Cauchy--Schwarz then gives $\sum_B q_B^2\ge z^2/s$, and (2) bounds the other side, so
\[
                 \frac{z^2}{4s}-\frac{3z}{2}
                      \le s(2k+4)=s(2s+6).
\]
Multiplying by $4s$ and completing the square gives
\[
                (z-3s)^2\le s^2(8s+33),
\]
so $z\le s(3+\sqrt{8s+33})$. Since $z\ge m-s$, the assumed obstruction requires
\[
                    m\le s(4+\sqrt{8s+33}).                   \tag{4}
\]
Since $T(k)$ is the least integer above $s(4+\sqrt{8s+33})$, the assumption $m\ge T(k)$ excludes (4). This proves the second bound in Theorem~\ref{main}. Section~\ref{cyc} gives the first. Both arguments used only the number $s$ of full columns, and both thresholds increase with $s$, so either bound works at all earlier widths, when fewer columns are full. Repeating the insertion until each column is full proves Theorem~\ref{main}.\done

\hd{What is gained}
The proof of the second bound uses only cycles of lengths one, two and three in the selected full column. For the quadratic bound in Section~\ref{cyc} a longer cycle may be needed. To build the support graphs one tests replacements individually, then searches for the displayed short cycles or an ordinary shortest cycle as in Section~\ref{cyc}.

The two bounds are complementary. At $k=8$ the quadratic proof needs only 64 rows, whereas $T(8)=95$. From $k=16$ onward the second bound saves rows, and before that it does not. Indeed $(k-3)^2>8(k-1)+33$ exactly when $k\ge16$. Then $4+\sqrt{8s+33}<k+1$, so the number below the floor sign in $T(k)$ is below $(k-1)(k+1)=k^2-1$ and $T(k)<k^2$, whereas for $k\le15$ the reverse inequality gives $T(k)\ge k^2$. Also $T(k)=(2\sqrt2+o(1))k^{3/2}$. Thus for every constant $0<c<1/2$ and sufficiently large $m$ one may take $\lfloor cm^{2/3}\rfloor$ columns, since $2\sqrt2\,c^{3/2}<1$.

The source columns need not resemble one another: an entry released using one matroid may be inserted by a cycle certified in another, freeing a label wanted by a third.

\paragraph{Query bound.}
A direct algorithm fills columns in order and inserts their entries one by one. It first tries the unused labels of the missing row in the new column. If a candidate is needed, it records one label outside $\cl(D)$ for each covered row, using an unused one immediately if possible. For the quadratic bound a breadth-first search from each vertex finds a shortest cycle. For the other bound it stores one legal replacement or six possible partners for each borrowable entry. It then searches the full colored graphs for loops, then pairs and finally triples with distinct colors, and keeps the labels on the first successful cycle. The matching used above to count arrows is unnecessary in the search.

For $N=\sum_i|Y_i|$, each insertion can tabulate all supports and test direct insertions in $O(kmN)$ independence queries. The graph searches then use only these tables. There are at most $km$ insertions. Thus $O(k^2m^2N)$ independence queries suffice in total.

\paragraph{Question.}
How many distinct column matroids can be accommodated when every row spans them all? Even a bound $m\ge Ck$ for an absolute constant $C$ would leave room for the two-row obstruction. The quadratic count in (3) is useful when a candidate group is large. For a linear bound one would need to handle groups of bounded average size as well.


\begin{thebibliography}{9}
\bibitem{GH} J. Geelen and P. J. Humphries, \emph{Rota's basis conjecture for paving matroids}, SIAM J. Discrete Math. \textbf{20} (2006), 1042--1045. \href{https://doi.org/10.1137/060655596}{doi:10.1137/060655596}.
\bibitem{HR} R. Huang and G.-C. Rota, \emph{On the relations of various conjectures on Latin squares and straightening coefficients}, Discrete Math. \textbf{128} (1994), 225--236. \href{https://doi.org/10.1016/0012-365X(94)90114-7}{doi:10.1016/0012-365X(94)90114-7}.
\bibitem{Mira} Mira,
\emph{Multiple symmetric exchange with required and forbidden labels},
\href{https://github.com/Mira-Cult/math/blob/85b63806bb4c38a7615f8bb7b33cc95835236d92/notes/combinatorics/serial-symmetric-exchange/manuscripts/acyclic.md}{research note, repository revision 85b6380 (2026)}.
\bibitem{MS} R. Montgomery and L. Sauermann,
\emph{Asymptotically-tight packing and covering with transversal bases in Rota's basis conjecture},
\href{https://arxiv.org/abs/2508.05601}{arXiv:2508.05601}.
\end{thebibliography}
\end{document}